\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[affil-it]{authblk}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Zhenyu Sun},
 pdftitle={Returning flows and Baez's conjecture on generic regularity in a no-slip cube}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\PV}{\mathbb P}
\newcommand{\op}{\mathcal C}
\newcommand{\res}{\mathcal Z}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Lin}{\mathcal L}
\newcommand{\ret}{\textup{(R)}}
\newcommand{\fit}{\textup{(P)}}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]
\title{Returning flows and Baez's conjecture\\
on generic regularity in a no-slip cube}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Consider the Navier--Stokes equations in a cube with no-slip walls.
Baez conjectured that independent Gaussian sums of the first $N$ Stokes
modes, used as initial velocity and steady force, almost surely give
smooth flow for every positive viscosity. We prove a conditional
negative answer, assuming that the unforced whole-space flow returns
uniformly to an open set in $L^4$ after rescaling.

Fix finitely many interior balls, a positive deadline and a compact
interval of positive viscosities. For all sufficiently large $N$ there
is an open set of data for which every Leray--Hopf solution loses
local Serrin regularity in each ball before the deadline, for every
critical pair with spatial exponent greater than three.
The same set works throughout the viscosity interval. Within any fixed
coefficient ball about zero, the relative Gaussian measure of this
obstruction lies between $\exp(-C N^{2/3})$ and $\exp(-c N^{2/3})$
in the sense of inner and outer measure. The upper bound requires
no return hypothesis.

Under the return hypothesis we obtain a two-sided estimate of order
$k^{-1}$ for the dissipation above frequency $k$ of a spatially
localized velocity, integrated up to a singular time. This estimate
holds for Leray--Hopf solutions with nonpositive local energy defect,
including those suitable in the target ball. We construct solutions
with this defect sign. A stronger
hypothesis identifies the asymptotic profile. These estimates leave
the long-time dissipation conjecture undecided.
\end{abstract}

\tableofcontents

\section{Introduction}\label{s:intro}

There are two random choices in Baez's regularity conjecture
\cite[Section~5]{Baez}. One chooses a velocity with which to start
the fluid and a force with which to keep stirring it. A singular flow
with zero force would by itself say little about this experiment.
Even if the initial velocity could be varied in an open set, the
probability of drawing zero force would still be zero.

A feature of the Navier--Stokes scaling suggests a way to allow both
choices to vary. At length $r$, the velocity in rescaled coordinates
is multiplied by $r$ and the force by $r^3$. A bounded force therefore
becomes smaller at each return to a finer scale. The wall presents
a different problem. Its effect on the pressure cannot be estimated
by the same change of units. We will remove the pressure before
rescaling and estimate the error made by observing only a part of
the flow. This will also allow us to measure the dissipation near a
singular point.

\subsection{The experiment and the whole-space hypothesis}

Let $\Om=(0,L)^3$. Write $L^2_\sigma(\Om)$ and $H^1_{0,\sigma}(\Om)$
for the closures of the smooth compactly supported divergence-free
fields in $L^2$ and $H^1$, respectively. On the first space let
$\mathsf A$ be the positive self-adjoint operator associated with
the form $\int_\Om\nabla v:\nabla w$ on the second.
Choose a real orthonormal eigenbasis $(e_j)$ in order of nondecreasing
eigenvalue, fixing any order within a multiple eigenspace.
For $(\mathbf a,\mathbf b)$ distributed according to standard Gaussian
measure $\gamma_{2N}$ on $\R^{2N}$, put
\begin{equation}\label{eq:data}
 u_0=\sum_{j=1}^N a_j e_j,\qquad f=\sum_{j=1}^N b_j e_j .
\end{equation}
The coefficients are independent and $f$ is independent of time.
Only the data are truncated. The velocity $U$ satisfies
\begin{equation}\label{eq:ns}
\begin{gathered}
 \partial_t U-\nu\Delta U+\Div(U\otimes U)+\nabla p=f,\qquad \Div U=0,\\
 U|_{\partial\Om}=0,\qquad U(0)=u_0 .
\end{gathered}
\end{equation}
Here $(v\otimes w)_{ij}=v_i w_j$ and $(\Div S)_i=\partial_j S_{ij}$,
with summation over repeated spatial indices.

For each $N$, Baez asks for a set of probability one on which the
flow stays smooth for every $\nu>0$ and the mean viscous dissipation
satisfies a lower bound independent of viscosity in units of
$U_{\rm rms}^3/L$. The two assertions involve quite different time
scales. We address the first on an arbitrarily short time interval.
We understand a classical flow to have the no-slip trace and the
usual energy balance. Our obstruction concerns interior regularity
alone and does not involve smoothness at the corners.

Our hypothesis concerns the unforced equation on $\R^3$ at viscosity
one. Let $E=L^4_\sigma(\R^3)$ be the $L^4$ closure of the smooth
compactly supported solenoidal fields. Equivalently,
$E=\PV L^4(\R^3)$, where $\PV$ is the whole-space Helmholtz
projection. Indeed a smooth compactly supported $f$ has
$\PV f=\curl A$ with $A=\curl(-\Delta)^{-1}f=O(|x|^{-2})$ at
infinity. Cutting off $A$ on expanding balls before taking the curl
gives convergence in $L^4$. Density and boundedness of $\PV$ give
the assertion. Write $S_tg$ for the mild
solution in $E$ with datum $g$, up to its maximal time. For $r>0$ and $y\in\R^3$ write
\begin{equation}\label{eq:res}
 \res_{r,y}g(x)=r g(y+rx),\qquad
 \|\res_{r,y}g\|_q=r^{1-3/q}\|g\|_q .
\end{equation}
An interval of length $r^2$ becomes an interval of length one.

\paragraph{Uniform return hypothesis \ret.}
There are a nonempty open set $\cA\subset E$, a number $0<a<1$,
constants $0<\theta_-<\theta_+<\infty$ and $m,M,\eta>0$ with the
following property. Each $g\in\cA$ admits a time
$\theta=\theta(g)\in[\theta_-,\theta_+]$ and a point $y=y(g)\in\R^3$
such that $S_tg$ exists through $\theta$ and
\begin{gather}
 m\le\|g\|_4,\qquad \sup_{0\le t\le\theta}\|S_tg\|_4\le M,
       \label{eq:leg}\\
 \dist_E\big(\res_{a,y}S_\theta g,E\setminus\cA\big)\ge\eta .
       \label{eq:room}
\end{gather}
The time and point can be chosen anew on each visit. We impose no
bound on $y$ and no continuity of these choices.

Even for the unforced equation this is a strong hypothesis. Iterating
the return from $g$ gives a velocity of $L^4$ norm at least
$m a^{-n/4}$ after $n$ steps, all within time
$\theta_+/(1-a^2)$. What makes the iteration useful in a cube is the
fixed distance $\eta$ in \eqref{eq:room}. Openness at the initial
time alone would give no quantitative margin at the next visit.

\subsection{Regularity and dissipation}

We use only the following properties of a Leray--Hopf solution of
\eqref{eq:ns}. It solves the equation in distributions, belongs to
$L^\infty_t L^2_\sigma\cap L^2_t H^1_{0,\sigma}$ on finite intervals,
is weakly continuous in $L^2$, has strong initial trace and satisfies
the global energy inequality from time zero. A solution is
\emph{suitable} in an interior cylinder if it has a pressure in
$L^{3/2}_{\loc}$ there and obeys the local energy inequality there.
For the dissipation estimates it will suffice that the local energy
defect, with the sign convention of \eqref{eq:sign}, be nonpositive.
This condition uses only the velocity. Suitable solutions satisfy it,
and Lemma~\ref{lem:exist} constructs solutions satisfying it in the
interior, without a pressure assumption at the wall.

Fix $\tau,R>0$, a compact interval
$K=[\nu_-,\nu_+]\subset(0,\infty)$, possibly a singleton, and a
nonempty finite collection of balls $B_j\Subset\Om$. Denote the
coefficient ball $\{|\mathbf a|^2+|\mathbf b|^2<R^2\}$ by $D_N(R)$.
Let $\mathcal E_N$ consist of those pairs in $D_N(R)$ for which
every Leray--Hopf solution $U$, at every viscosity $\nu\in K$,
satisfies in each prescribed ball and for every indicated pair
\begin{equation}\label{eq:serrin}
 U\notin L^p_{\loc}\big((0,\tau);L^q_{\loc}(B_j)\big)
 \qquad\left(3<q\le\infty,\quad \frac2p+\frac3q=1\right).
\end{equation}
Local membership means finiteness on every product of a compact
time interval and a closed interior subball. A finite covering
argument shows that \eqref{eq:serrin} forces a point with no essentially
bounded space-time neighborhood. The obstruction occurs at positive
time and away from the edges of the cube.

\begin{theorem}[Gaussian data]\label{th:gauss}
For all sufficiently large $N$ there is a Borel set
$\mathcal U_N\supseteq\mathcal E_N$ with
\[
 \frac{\gamma_{2N}(\mathcal U_N)}{\gamma_{2N}(D_N(R))}
 \le \exp(-cN^{2/3}).
\]
Under \ret\ there is also an open set $\cQ_N\subset\mathcal E_N$ with
\begin{equation}\label{eq:prob}
 \frac{\gamma_{2N}(\cQ_N)}{\gamma_{2N}(D_N(R))}
 \ge \exp(-CN^{2/3}).
\end{equation}
The constants $c,C>0$ are independent of $N$.
\end{theorem}

The two sets avoid a measurability assumption about quantification
over viscosities or weak solutions. The ball itself has log probability
$-N\log N+O_R(N)$. The theorem gives no estimate for the proportion
of samples outside that ball that lose regularity.

\begin{corollary}\label{cor:baez}
Under \ret, the generic regularity assertion of Baez fails for every
sufficiently large $N$.
\end{corollary}
\begin{proof}
Take one ball and $K=\{1\}$. Every set of full Gaussian measure meets
$\cQ_N$. A global smooth flow for such a pair would satisfy the energy
inequality and be locally bounded, contrary to \eqref{eq:serrin}.
\end{proof}

For the second result we work in viscosity-one units,
\begin{equation}\label{eq:units}
 s=\nu t,\qquad u(s)=\nu^{-1}U(s/\nu),\qquad F=\nu^{-2}f .
\end{equation}
The pressure is divided by $\nu^2$. For a spatial cutoff $\chi$ write
$v=\chi u$, extended by zero to $\R^3$. Write $P_I$ for the orthogonal
Fourier projection to $|\xi|\in I$ and $P_{\ge k}=P_{[k,\infty)}$.
We use the unitary transform with phase $e^{-ix\cdot\xi}$.
These projections measure the frequencies of a local observation
of the solution. The eigenbasis in \eqref{eq:data} enters only in
preparing the data.

\begin{theorem}[Dissipation up to a singular time]\label{th:tail}
Assume \ret\ and take the sets $\cQ_N$ constructed in
Theorem~\ref{th:gauss}. Fix a pair in $\cQ_N$, a viscosity in $K$
and one target ball $B_j$. For every Leray--Hopf solution
satisfying \eqref{eq:sign} in $(0,\nu\tau)\times B_j$ in the units
\eqref{eq:units}, there are $0<T<\nu\tau$ and a cutoff
$0\le\chi\le1$ in $C_c^\infty(B_j)$, equal to one near an interior
backward singular point at time $T$, such that
\begin{equation}\label{eq:tail}
 \int_0^T\|\nabla P_{\ge k}v(s)\|_2^2\dd s\asymp k^{-1}
 \qquad(k\to\infty).
\end{equation}
More precisely, for some $0<\alpha<\beta$ and
$I_\ell=[\alpha/\ell,\beta/\ell]$,
\begin{equation}\label{eq:band}
 c\ell\le
 \int_{T-\ell^2}^{T-\ell^2/2}\|\nabla P_{I_\ell}v(s)\|_2^2\dd s
 \le\int_0^T\|\nabla P_{I_\ell}v(s)\|_2^2\dd s\le C\ell
\end{equation}
for all sufficiently small $\ell>0$. In particular,
\[
 v\in L^2(0,T;H^\sigma(\R^3))\quad\Longleftrightarrow\quad
 \sigma<3/2 .
\]
\end{theorem}

A point is backward singular if the velocity is essentially unbounded
in every sufficiently small backward parabolic cylinder ending there.
Here $\asymp$ denotes two-sided bounds by positive constant multiples
independent of the scale. In \eqref{eq:band} the interval giving the
lower bound shrinks with the wavelength. The upper bound has to account
for all earlier times. A short heat evolution detects the part of
each late slice that must be present for blowup to occur. An energy
estimate for high frequencies then controls the cumulative effect of
the nonlinearity.

\subsection{Relation to previous work}

The whole-space input is motivated by the returning classes in
OpenAI's fifth preprint on unforced blowup \cite{V}. In
Section~\ref{s:limit} we state the uniform fit needed from that
construction and deduce \ret\ from it. We take the existence of such
a class as an external hypothesis. All uses of whole-space blowup
in Theorems~\ref{th:gauss} and~\ref{th:tail} are through \ret.

The conditional obstruction to generic regularity also appears in
drafts of the Blake Stone mathematics project. A reduction at one
viscosity rules out a continuous $L^4$ mild trajectory
\cite[Theorem~1]{StoneC}. Theorem~1.1 of \cite{StoneS} gives
an open set of pairs producing breakdown in a prescribed ball before
a deadline, and also treats steady forcing from rest. For an arbitrary
compact viscosity interval it uses the additional control hypothesis
of that paper. Theorems~1.1 and~1.2(ii) of \cite{StoneD} count
singularities at viscosities growing with $N$ for the unweighted
law, including counts in prescribed regions and time windows under
an additional energy inequality. Here we keep the viscosity interval
fixed. Placing a different initial field for each member of a finite
cover of that interval avoids a control hypothesis. The resulting
bounds quantify simultaneous loss of Serrin regularity for every
Leray--Hopf solution in a fixed coefficient ball. Goel \cite{Goel} considers prescribed
blowup sets in smooth containers under a different hypothesis.

Two related spectral results concern unforced flows. Under a local
temporal Type~I bound or a uniform weak $L^3$ bound, Huang
\cite[Theorem~A]{Huang} detects an active group of dyadic bands
through the terminal time. Its $L^2$ estimate already gives a
band dissipation lower bound on a final time window. For returning
whole-space flows, Stone \cite{StoneF} studies the kinetic energy
remaining above a frequency threshold at the singular time.
In \eqref{eq:tail} we integrate the dissipation of a localized,
forced flow over its entire history up to that time.

We use Kwon's local projection and interior criterion \cite{Kwon}
to control the velocity near the edge of the observed region from
time zero. We also derive an energy inequality on $\R^3$ for the
projected field by localizing its energy defect. These estimates
allow a comparison with the whole-space flow at each return.

At length $\lambda$ we can initiate a return with squared $L^2$ norm
of order $\lambda$. The first $N$ modes allow $\lambda$ of order
$N^{-1/3}$. To accommodate this field in the coefficient ball, we reduce
the squared radius by $O(\lambda)$ and keep a fixed fraction of the
directions. In $2N$ dimensions this leaves a volume fraction of at
least $\exp(-CN\lambda)$, accounting for the exponent
in \eqref{eq:prob}. For the reverse estimate we measure the linear
Stokes evolution in the critical norm
$\sup_{t>0}t^{1/8}\|e^{-t\mathsf A}u_0\|_4$. Its Lipschitz constant
on coefficient space is $O(N^{1/6})$. On a sphere of fixed radius
the corresponding concentration exponent is $N/(N^{1/6})^2=N^{2/3}$.

\section{The equation on an interior ball}\label{s:local}

We work in the units \eqref{eq:units}. Unless the domain is indicated,
norms of fields on the cube are taken on $\Om$, and norms of projected
fields on $\R^3$. We abbreviate $L^p_tL^q_x$ to $L^pL^q$ when the
interval is clear. Constants in estimates may change from line to line.
All estimates on time slices of energy-class fields are understood
almost everywhere unless a continuous representative is specified.

\subsection{Removing the pressure}

Multiplication by a spatial cutoff $\phi\in C_c^\infty(B)$,
$B\Subset\Om$, would leave a term $p\nabla\phi$ in the equation.
Taking the curl first avoids this term. Following
\cite[Lemma~2.5]{Kwon}, put
\[
 \op=\curl(-\Delta)^{-1},\qquad P_\phi u=\op(\phi\curl u),
 \qquad \PV=\op\curl .
\]
The inverses here are whole-space operators. Every distribution
originally defined only in the cube is localized before inversion.
Since $\PV=I+\nabla(-\Delta)^{-1}\Div$, the product rule gives
\begin{equation}\label{eq:corr}
 \begin{aligned}
 P_\phi u&=\phi u+h_\phi,\\
 h_\phi&=\nabla(-\Delta)^{-1}(\nabla\phi\cdot u)
                    -\op(\nabla\phi\times u),\\
 \|h_\phi\|_{H^1}&\le C_\phi\|u\|_{L^2(\supp\phi)} .
 \end{aligned}
\end{equation}
Indeed the sources are compactly supported. Fractional integration
from $L^{6/5}$ to $L^2$ bounds the undifferentiated potentials, and
the differentiated operators are bounded on $L^2$. One more derivative
gives $\|h_\phi\|_{H^2}\le C_\phi\|u\|_{H^1(B)}$.
Away from $\supp\nabla\phi$ the correction is harmonic. On sets
separated from that support, each fixed spatial derivative is bounded
by a constant times $\|u\|_{L^1(\supp\phi)}$, by the kernel formula.

Write $S=u\otimes u$ and $\Lin=\partial_s-\Delta$. Commuting the
derivatives through the cutoff gives
\begin{align}
 \Lin P_\phi u&=-\PV\Div(\phi S)+E_\phi+P_\phi F,\label{eq:proj}\\
 E_\phi&=[P_\phi,\Delta]u+\PV(S\nabla\phi)
                 +\op(\nabla\phi\times\Div S),\label{eq:com}\\
 [P_\phi,\Delta]u
 &=-2\partial_j P_{\partial_j\phi}u+P_{\Delta\phi}u .\notag
\end{align}
For example, $\phi\curl\Div S=\curl\Div(\phi S)
-\curl(S\nabla\phi)-\nabla\phi\times\Div S$.
All vector terms in \eqref{eq:proj} are solenoidal.
On a ball strictly inside the region where $\phi=1$, moving derivatives
onto separated kernels bounds $E_\phi$ and its spatial derivatives
by $C(\|u\|_{L^1(B)}+\|u\|_{L^2(B)}^2)$. For solenoidal $F$,
\eqref{eq:corr} and local integrability of the order $-1$ kernels
give $\|P_\phi F\|_\infty\le C_\phi\|F\|_{L^\infty(B)}$.

\subsection{The sign of the energy defect}

A pressure-free equation is useful for weak solutions only if one can
also control the energy of the projected field. For spatial convolution
at radius $\eps$ with a smooth compactly supported approximate identity,
write
\[
 R_\eps(b)=(b\otimes b)_\eps-b_\eps\otimes b_\eps,\qquad
 J_\eps(b)=\nabla b_\eps:R_\eps(b).
\]
In the interior at positive times we shall use the condition
\begin{equation}\label{eq:sign}
 J_\eps(u)\longrightarrow J\quad\text{in distributions},
 \qquad J\le0 .
\end{equation}
The sign is invariant under rescaling. For
$b(t,y)=\rho u(s_0+\rho^2t,x_0+\rho y)$ one has
$J_\eps(b)(t,y)=\rho^4 J_{\rho\eps}(u)(s_0+\rho^2t,x_0+\rho y)$.
There are two useful sufficient conditions.

First, for a suitable solution, the spatially mollified equation
tested against $u_\eps$ has $+J_\eps(u)$ on the right of its energy
balance. The remaining commutator is a divergence of a product of
$R_\eps(u)$ with $u_\eps$, tending to zero in distributions by local
$L^3$ integrability. The pressure product converges by local
$L^{3/2}$ integrability and the viscous terms by energy regularity.
The local energy inequality gives precisely the sign in \eqref{eq:sign}.

Second, suppose that one of the local norms in \eqref{eq:serrin} is
finite on compact subcylinders. Energy interpolation gives
\[
 u\in L^{2q/3}L^{2q/(q-2)}
\]
there, with $L^\infty L^2$ at $q=\infty$. Multiplication by the
$L^pL^q$ factor gives $u\otimes u\in L^2L^2$, or equivalently
$u\in L^4L^4$. Hence $R_\eps(u)\to0$ locally in $L^2L^2$ and
$J=0$. This argument requires no information on the pressure.

\begin{lemma}[Localization of the defect]\label{lem:flux}
For $w=P_\phi u$ and any bounded time interval of finite energy,
\begin{equation}\label{eq:flux}
 \|J_\eps(w)-\phi^3J_\eps(u)\|_{L^1L^1(\R^3)}\longrightarrow0 .
\end{equation}
Here $u$ is extended by zero outside the cube. For a field given
only on $B$, first multiply by a smooth cutoff supported in $B$
and equal to one near $\supp\phi$. This leaves $P_\phi u$ and the
weighted defect unchanged for small $\eps$ since only solenoidality
near $\supp\phi$ is used in \eqref{eq:corr}.
\end{lemma}
\begin{proof}
Energy interpolation gives $u\in L^4L^3\cap L^2L^6$, and
\eqref{eq:corr} gives $h_\phi\in L^\infty H^1\cap L^2H^2$.
In particular $\nabla h_\phi\in L^2L^3$. To commute $\phi$ through
the mollifier let $c_\eps=(\phi u)_\eps-\phi u_\eps$.
The cutoff difference contributes a factor $O(\eps)$. Young's
convolution inequality gives
\begin{align*}
 \|c_\eps\|_{L^4L^6}&\le C\eps^{1/2}\|u\|_{L^4L^3},&
 \|\nabla c_\eps\|_{L^2L^3}&\le C\|u\|_{L^2L^3},\\
 \|(\phi^2 S)_\eps-\phi^2 S_\eps\|_{L^2L^2}
 &\le C\eps^{1/2}\|S\|_{L^2L^{3/2}} .
\end{align*}
The gradient of the kernel costs at most one inverse radius.
In the tensor product of $(\phi u)_\eps$ with itself, terms containing
$c_\eps$ tend to zero in $L^2L^2$ by the first estimate and boundedness
in $L^4L^3$. Products involving $h_\phi$ converge in the same space
by $L^4L^3$ times $L^4L^6$ and by $h_\phi\in L^4L^4$. Thus
\[
 R_\eps(w)-\phi^2 R_\eps(u)\to0\ \text{in }L^2L^2,\qquad
 \nabla w_\eps-\phi\nabla u_\eps=O(1)\ \text{in }L^2L^3 .
\]
Pair the first difference with $\nabla w_\eps$ and the second
with $\phi^2R_\eps(u)\to0$ in $L^2L^{3/2}$.
\end{proof}

\subsection{Existence with a nonpositive local defect}

Condition \eqref{eq:sign} is enough for the local energy arguments
below. To obtain it on a cube we can take the limit in the energy
identity for a projected velocity. This avoids a global estimate for
the pressure. Compare the corrected energy argument in
\cite[Section~2]{StoneD}.

\begin{lemma}\label{lem:exist}
For the data \eqref{eq:data} and every $\nu>0$ there is a global
Leray--Hopf solution satisfying \eqref{eq:sign} in the interior.
\end{lemma}
\begin{proof}
Use \eqref{eq:units}. In the equation for $u_n$ replace $u\otimes u$
by $S_n=u_n\otimes a_n$, where $a_n$ is the spatial mollification at
radius $1/n$ of the zero extension of $u_n$. This extension is
solenoidal. The transport term has zero pairing with $u_n$ since
$u_n$ has zero trace, even though $a_n$ need not vanish at the wall.

Galerkin projection onto Stokes modes gives the energy identity
and hence bounds in $L^\infty L^2\cap L^2H^1_0$ on each finite
interval, uniformly in both indices. The advecting fields obey the
corresponding bounds on $\R^3$. Interpolation gives an $L^{4/3}L^2$
bound for the tensors. The time derivatives of the velocities are
therefore bounded in $L^{4/3}$ with values in the dual of
$H^1_{0,\sigma}$, since the spectral projections contract the form
norm. Compactness in $L^2L^2$ follows by retaining finitely many
modes, equicontinuous in time, and bounding the squared tail beyond
mode $j$ by the integrated Dirichlet energy divided by the next
eigenvalue. The same argument gives weak $L^2$ convergence of time
slices at every time, by density. First let the Galerkin dimension
tend to infinity. At fixed $n$ the mollified fields converge in
$L^2L^\infty$ and are bounded in $L^\infty L^\infty$, so the
tensors converge in $L^2L^2$. The time derivative now lies in
$L^2$ of the dual form domain, so testing with $u_n$ gives energy
equality.

Now let $n$ tend to infinity along a subsequence, taking a diagonal
limit over finite intervals. By the same compactness and the uniform
$L^{10/3}$ bounds, both $u_n$ and $a_n$ converge strongly in $L^3$
on finite cylinders to $u$. For $a_n$ use also convergence of the
mollifications of the limiting zero extension. In particular
$S_n\to u\otimes u$ in $L^{3/2}$. This gives the weak equation.
The de Rham theorem recovers a distributional pressure.
Lower semicontinuity gives the energy inequality from zero and from
almost every starting time, using strong $L^2$ convergence at almost
every time. Weak continuity and the inequality at zero give the
strong initial trace.

Fix an interior cutoff $\phi$ and work on a ball strictly inside
$\{\phi=1\}$. Put $V_n=P_\phi u_n$, $H_n=u_n-V_n$,
$q_n=\mathcal R_i\mathcal R_j(\phi S_n)_{ij}$ with $\mathcal R_i$
the whole-space Riesz transforms, and $g_n=E_\phi+P_\phi F$, using
$u_n,S_n$ in \eqref{eq:com}. Formula \eqref{eq:proj} gives
\[
 \Lin V_n+(a_n\cdot\nabla)V_n+\nabla q_n
 =g_n-(a_n\cdot\nabla)H_n .
\]
For fixed $n$ the projected pressure is locally in $L^2$, so
$\partial_s V_n\in L^2H^{-1}$ on each smaller ball. We may therefore
test with $V_n$ times a smooth compactly supported function by
regularizing in time. With $e_n=|V_n|^2/2$ this gives
\[
 \Lin e_n+|\nabla V_n|^2+\Div(e_n a_n+q_n V_n)
       +((a_n\cdot\nabla)H_n)\cdot V_n=g_n\cdot V_n .
\]
The separated kernels in \eqref{eq:corr} and \eqref{eq:com} give
strong convergence of $H_n,\nabla H_n$ in $L^3L^\infty$ and of
$g_n$ in $L^{3/2}L^\infty$ on this ball. Also $q_n\to q$ in
$L^{3/2}$ and $V_n\to V$ in $L^3$. Thus the limiting fields obey
the corresponding inequality with $\le$ and with $a_n$ replaced
by $u$.

Finally mollify the limiting projected equation in space. In the
term $\Div(u\otimes u)$ split off $\Div R_\eps(u)$ and write
$u_\eps=V_\eps+H_\eps$ in the transported factor. Testing with
$V_\eps$ yields the same limiting balance, now with the additional
term $\lim_{\eps\to0}J_\eps(u)$ on the right. Indeed
$\nabla V_\eps:R_\eps(u)$ differs from $J_\eps(u)$ by a term
tending to zero in $L^1$, as does $R_\eps(u)^T V_\eps$, since
$R_\eps(u)\to0$ in $L^{3/2}$ and $\nabla H$ is locally bounded.
All other terms converge, including the mollified Dirichlet energy,
so this distributional limit exists. Comparing the two balances
gives, with $e=|V|^2/2$,
\[
 J=\Lin e+|\nabla V|^2+\Div(eu+qV)
       +((u\cdot\nabla)H)\cdot V-g\cdot V\le0 .
\]
The limit defining $J$ involves only $u$, so the local distributions
agree on overlaps. Such balls cover the interior.
\end{proof}

\subsection{An interior criterion with a bounded force}\label{s:kwon}

We give the local estimate in unit coordinates so it can be used both
at the initial time and near a singularity. Let $B_b=B_b(0)$ in this
subsection and $Q_b=(-b^2,0)\times B_b$.
Fix $2<d\le3$. For the perturbed equation
\begin{equation}\label{eq:kw}
 (\partial_t-\Delta)V+
 \Div(V\otimes V+V\otimes H+H\otimes V)+\nabla q=g
\end{equation}
with $V,H,g$ solenoidal, Kwon's criterion
\cite[Definition~2.4 and Theorem~3.1]{Kwon} gives a uniform bound
on $V$ in $Q_{1/2}$ if the solution is suitable and the sum
\begin{equation}\label{eq:small}
 \|V\|_{L^dL^4}+\|q\|_{L^{d/2}L^2}
 +\|H\|_{L^d W^{1,\infty}}+\|g\|_{L^{d/2}L^\infty}
\end{equation}
is sufficiently small on $Q_1$. Here $2/d+3/4<2$. In fact one may always apply the criterion with
$r=\min(d,129/64)$ and $m=3$ by H\"older's inequality on $Q_1$.
Then $\sigma=2-2/r-3/m=1-2/r$ lies in $(0,1/129]$, within the
range of the oscillation lemma \cite[Lemma~3.3]{Kwon}.\footnote{In
the harmonic pressure estimate on p.~14 of the cited preprint,
the oscillation gains a factor $\theta$ and the spatial norm a
factor $\theta^{6/m}$. The resulting exponent is
$-3+2\sigma+1+6/m=2-4/r$, which still exceeds the required
$\beta<1-2/r$. In the pressure splitting for (3.12) only the
local $L^1$ norm on $B_R$ is needed. It follows from the
$L^{m/2}$ bound by H\"older's inequality.}
Suitability includes energy regularity, $q\in L^{3/2}(Q_1)$,
$H\in L^2L^\infty$, $g\in L^1L^2$ and, with $e=|V|^2/2$,
\begin{equation}\label{eq:lei}
 (\partial_t-\Delta)e+|\nabla V|^2+
 \Div\big(e(V+H)+qV\big)+(V\cdot\nabla)H\cdot V\le g\cdot V .
\end{equation}

Let $b$ solve the viscosity-one equation with bounded solenoidal force
$G_0$ on $I\times B_2$, where $I\subseteq(-1,0)$ is an interval.
Assume energy regularity and \eqref{eq:sign} there. Choose a
nonnegative $\phi\in C_c^\infty(B_2)$ equal to one near
$\overline B_{3/2}$, and set $V=P_\phi b$, $H=b-V$ in $B_{3/2}$.
Thus $H$ is harmonic there and solenoidal. Take
$\beta_0\in C_c^\infty(B_{4/3})$ equal to one near $\overline B_1$.
With $\mathcal R_i$ the Riesz transforms on $\R^3$, define
\begin{align*}
 A_0&=\phi b\otimes b-\beta_0 H\otimes H,\qquad
 q=\mathcal R_i\mathcal R_j(A_0)_{ij},\\
 g&=E_\phi(b)+P_\phi G_0-\PV\Div(\beta_0 H\otimes H).
\end{align*}
Since $A_0=V\otimes V+V\otimes H+H\otimes V$ on $B_1$,
\eqref{eq:proj} gives \eqref{eq:kw} there. In particular $g$ remains
solenoidal. If $M_b=\|b\|_{L^d(I;L^4(B_2))}$, then on $I\times B_1$
the sum \eqref{eq:small} is at most
\begin{equation}\label{eq:ksum}
 C\big(M_b+M_b^2+\|G_0\|_\infty\big).
\end{equation}
Indeed \eqref{eq:corr} controls $V$, the separated kernel estimates
control $H$ and $E_\phi$, and the Riesz transforms are bounded on
$L^2$. The last term of $g$ is bounded in $L^\infty_x$ by its $H^2$
norm, at most $C\|b(t)\|_{L^1(B_2)}^2$ by harmonicity.

The energy bounds also give $b\in L^{10/3}$, hence $q\in L^{5/3}$,
and $H\in L^\infty W^{1,\infty}$ on the smaller ball.
Mollifying \eqref{eq:kw} in space now gives \eqref{eq:lei}.
The terms involving $H$ pass to the limit by these bounds,
and Lemma~\ref{lem:flux} gives the sign of the only remaining defect
since $\phi\ge0$. In particular, when $I=(-1,0)$, smallness of
$M_b+\|G_0\|_\infty$ implies boundedness of $b$ on $Q_{1/2}$.
The bound for $H$ itself can depend on the energy of $b$.

\subsection{The transition region at the initial time}\label{s:ann}

In an interior ball $B$ about $x_0$ choose a smooth radial cutoff
$0\le\chi\le1$, equal to one on a smaller concentric ball and zero
outside a slightly larger one compactly contained in $B$. Choose
a closed annulus $J$ containing the transition region in its interior
and a larger open annulus $J'$ with $J\Subset J'\Subset B$, both
separated from $x_0$.

We shall insert a field at length $\lambda\ll1$ near $x_0$.
Allowing the initial velocity on $J'$ and the local force to grow
slowly with $1/\lambda$ will let us keep a fixed fraction of the
directions in coefficient space. For definiteness set $\alpha_0=1/32$.

\begin{lemma}\label{lem:ann}
Suppose \eqref{eq:sign} holds on $(0,S_0)\times B$, with $S_0>0$
fixed, and
\begin{equation}\label{eq:budget}
 \begin{aligned}
 \|u\|_{L^\infty L^2}+\|\nabla u\|_{L^2L^2}+\|F\|_2&\le M_1,\\
 \|u(0)\|_{C^{\alpha_0}(\overline{J'})}+\|F\|_{L^\infty(B)}
 &\le M_1\lambda^{-1/16}.
 \end{aligned}
\end{equation}
The time norms are over $(0,S_0)$. For all sufficiently small $\lambda$,
\[
 \|u\|_{L^\infty((0,\lambda)\times J)}
 \le C\lambda^{-3/16}.
\]
The constant and threshold depend only on the fixed sets, $S_0$ and $M_1$.
\end{lemma}
\begin{proof}
Take $\rho=\lambda^{1/8}$ and center a backward cylinder of radius
$\rho$ at $(\lambda,x)$, $x\in J$. The initial time falls inside
this cylinder at $t_c=-\lambda/\rho^2$. On $(t_c,0)\times B_2(0)$ put
\[
 b(t,y)=\rho u(\lambda+\rho^2t,x+\rho y),\qquad
 G_0(y)=\rho^3 F(x+\rho y).
\]
For small $\lambda$, $B_{2\rho}(x)\Subset J'$. Take $d=2+1/64$.
Energy interpolation gives a uniform $L^{8/3}L^4$ bound, so
\begin{equation}\label{eq:timesmall}
 M_b\le C\rho^{1/4-2/d}\lambda^{1/d-3/8}
      = C\lambda^{3/(4d)-11/32}=o(1).
\end{equation}
Also $\|G_0\|_\infty=O(\rho^3\lambda^{-1/16})=o(1)$.
Section~\ref{s:kwon} gives a suitable projected equation with
\eqref{eq:small} small on this part of the cylinder.

It remains to fill the portion $-1<t<t_c$. We have the freedom to
extend the projected equation with a drift and a force of our choice.
Its initial trace $V_0=P_\phi(\rho u(0,x+\rho\,\cdot))$ satisfies
\[
 \|V_0\|_{C^{\alpha_0}(\R^3)}\le C\rho\lambda^{-1/16}.
\]
For the correction in \eqref{eq:corr}, an order $-1$ kernel on bounded
compact sources has modulus of continuity at distance $h<1/2$ at most
$Ch(1+|\log h|)$ times the source bound. This follows by integrating
$C|y|^{-2}$ out to $2h$ and $Ch|y|^{-3}$ beyond $2h$ over the
bounded range, using the bounded gradient farther out.

For $l=t_c-t>0$ set
\begin{equation}\label{eq:extension}
 V=e^{l\Delta}V_0,\qquad H=-V/2,\qquad q=0,\qquad g=-2\Delta V .
\end{equation}
The three transport tensors cancel, and the sign of the force accounts
for running the heat evolution backwards in $t$. Equation
\eqref{eq:lei} holds with equality. Heat kernel cancellation gives
\[
 \|\nabla^j V(t)\|_\infty\le C\rho\lambda^{-1/16}
 l^{-(j-\alpha_0)/2}\quad(j=1,2),\qquad
 \|V(t)\|_\infty\le C\rho\lambda^{-1/16}.
\]
Since $d(1-\alpha_0/2)<2$, the contribution to \eqref{eq:small}
is $O(\rho\lambda^{-1/16})=o(1)$, including that of $\Delta V$ in
$L^{d/2}L^\infty$. The gradient is square integrable.

All terms in the weak formulations are integrable up to the cut.
On the physical side $qV\in L^{10/9}$ by the energy bounds,
$g\in L^1L^2$ pairs with $V\in L^\infty L^2$, and
$\nabla H\in L^\infty L^\infty$. On the extension side the worst
power of $l^{-1}$ in the force integral is
$d(1-\alpha_0/2)/2=8127/8192<1$.
The traces of $V$ agree strongly in $L^2$ by \eqref{eq:corr} and the
initial trace of $u$. Taking good starting times down to $t_c$ in
the positive-time inequality and adding the equality on the other
side proves \eqref{eq:lei} across the cut. The equation glues by the
same trace, since only $V$ is differentiated in time.

Kwon's criterion now bounds $V$ on $Q_{1/2}$. On the physical part,
$|H|\le C\|b(t)\|_{L^2(B_2)}\le C\rho^{-1/2}$ by harmonicity and
the first line of \eqref{eq:budget}. As $t_c>-1/4$, scaling back
gives the bound $C\rho^{-3/2}$ for the whole interval $(0,\lambda)$.
A finite spatial cover proves the assertion.
\end{proof}

\section{Comparison with the whole-space flow}\label{s:global}

We now keep the cutoff $\chi$ fixed and consider both
\[
 v=\chi u,\qquad w=P_\chi u=v+h,\qquad h=h_\chi .
\]
The field $v$ is the one we observe. The solenoidal field $w$ is
the one we evolve. Keeping them separate will matter in estimating
high frequencies.

\subsection{The equation and its energy inequality}

Under the hypotheses of Lemma~\ref{lem:ann}, on $0<s<\lambda$ we have
\begin{equation}\label{eq:global}
 \Lin w=-\PV\Div(v\otimes v)+\PV\Div D_*+\PV G,\qquad
 D_*=D_0-\chi(1-\chi)S .
\end{equation}
Indeed $\chi S=v\otimes v+\chi(1-\chi)S$, and expanding the
commutators in \eqref{eq:proj} gives
\begin{align*}
 (D_0)_{\cdot j}&=-2P_{\partial_j\chi}u,\\
 G&=P_{\Delta\chi}u+P_\chi F+\PV(S\nabla\chi)\\
  &\quad+\sum_j\big\{\partial_j\op(\nabla\chi\times S_{\cdot j})
           -\op((\partial_j\nabla\chi)\times S_{\cdot j})\big\}.
\end{align*}
Each column of $D_0$ and the vector $G$ are solenoidal.
The essential estimates are
\begin{equation}\label{eq:coefs}
 \begin{aligned}
 \|h\|_{L^\infty H^1}+\|h\|_{L^2H^2}&\le C,\\
 \|D_*\|_{L^\infty L^2}+\|G\|_{L^\infty L^2}
 &\le C\lambda^{-3/16},\qquad D_*\in L^2H^1 .
 \end{aligned}
\end{equation}
For the terms containing $S$ use
$\|S\|_{L^2(J)}\le\|u\|_{L^\infty(J)}\|u\|_2$ and
Lemma~\ref{lem:ann}. The operators acting on these compact sources
are bounded on $L^2$ or map $L^{6/5}$ to $L^2$. The same annular bound
and $\nabla u\in L^2L^2$ give the asserted derivative of
$\chi(1-\chi)S$. Formula \eqref{eq:corr} handles the remaining terms.

To compare velocities, expand $v=w-h$ and put
\[
 D=D_*-h\otimes h,\qquad D_w=w\otimes h+h\otimes w+D .
\]
Then $\Lin w=-\PV\Div(w\otimes w)+\PV\Div D_w+\PV G$.
The energy inequality for this equation is
\begin{equation}\label{eq:energy}
 \tfrac12\|w(t)\|_2^2+\int_s^t\|\nabla w\|_2^2
 \le \tfrac12\|w(s)\|_2^2+
 \int_s^t\big(\langle G,w\rangle-\langle D_w,\nabla w\rangle\big).
\end{equation}
The brackets denote spatial $L^2$ pairings. To prove the inequality,
take the $L^2$ pairing of the spatially mollified equation with
$w_\eps$. At fixed $\eps$ the time derivative lies in $L^2L^2$.
Indeed $w\otimes w\in L^\infty L^1$, so its mollified divergence
lies in $L^\infty L^2$. The remaining terms lie in $L^2L^2$ after
mollification, since $w\in L^2H^1$ and $D_w,G\in L^2L^2$.
For the latter inclusion use $w\in L^{8/3}L^4$ and
$h\in L^\infty L^4$. The coefficient terms converge strongly. The possible defect is the integral of
$J_\eps(w)$. By Lemma~\ref{lem:flux} its limit against a nonnegative
time test function is the defect of $u$ tested with the additional
compact weight $\chi^3$, hence is nonpositive. This gives the
distributional energy inequality. The map $P_\chi$ is bounded on
$L^2$ by \eqref{eq:corr}, so $w$ is weakly continuous with strong
initial trace. Consequently \eqref{eq:energy} holds for almost every
starting time $s$, also for $s=0$, and for every later $t<\lambda$ by
weak lower semicontinuity. Call such a starting time admissible.

\subsection{Stability on one interval}

At time $s$, point $x$ and length $0<r\le\lambda$ put
$W(t)=\res_{r,x}w(s+r^2t)$. Evaluate $h,D,G$ at
$(s+r^2t,x+r\,\cdot)$ and multiply by $r,r^2,r^3$, respectively,
to obtain $h_r,D_r,G_r$. The scaled equation has the same form,
with
\begin{equation}\label{eq:zoom}
 \|h_r\|_{L^\infty L^4}\le Cr^{1/4},\quad
 \|D_r\|_{L^\infty L^2}\le Cr^{1/2}\lambda^{-3/16},\quad
 \|G_r\|_{L^\infty L^2}\le Cr^{3/2}\lambda^{-3/16}.
\end{equation}
In particular all three bounds are $O(r^{1/4})$, uniformly for
$r\le\lambda<1$. In the next argument the coefficients are the
functions obtained from the given solution, held fixed during the
comparison.

\begin{lemma}\label{lem:stability}
Fix $0<B_0<\infty$. Let $s$ be admissible, $W(0)\in L^2_\sigma(\R^3)\cap E$,
$0<b\le B_0$ and $s+r^2b<\lambda$. Suppose $S_tg$ exists on $[0,b]$
with $\sup_{[0,b]}\|S_tg\|_4\le M_*$. If
$\|W(0)-g\|_4+r^{1/4}$ is sufficiently small, $W$ is mild on $[0,b]$,
continuous in $E$, and
\begin{equation}\label{eq:stability}
 \sup_{0\le t\le b}\|W(t)-S_tg\|_4
 \le C_*(\|W(0)-g\|_4+r^{1/4}).
\end{equation}
The bounds depend only on $B_0,M_*$ and \eqref{eq:zoom}.
The endpoint $s+r^2b$ is admissible.
\end{lemma}

\begin{proof}
First solve the mild equation with these coefficients and datum
$W(0)$, calling the result $Z$. The heat kernel estimates
\begin{equation}\label{eq:heat}
 \|e^{t\Delta}\PV\Div\|_{2\to4}\le Ct^{-7/8},\qquad
 \|e^{t\Delta}\PV\|_{2\to4}\le Ct^{-3/8}
\end{equation}
follow by splitting the heat operator in two and using $L^2$
boundedness of $\PV$. They give the usual local contraction in
$C L^4$ for $S_t$ as well. On a subinterval of length $\delta\le1$
the integral map for the difference from $S_tg$ sends a difference
of norm $X\le1$ to one of norm at most
\[
 e_0+C\delta^{1/8}(2M_*+1)X+C'(1+M_*)r^{1/4},
\]
where $e_0$ is the initial difference on that subinterval.
The Lipschitz constant on this ball is at most
$C\delta^{1/8}(2M_*+2+Cr^{1/4})$. The convolutions are continuous
in $L^4$ even for bounded measurable $L^2$ inputs, by integrability
at zero and strong continuity away from zero. Choose $\delta$ for
contraction and iterate over at most $1+B_0/\delta$ pieces, taking
the initial error and $r$ sufficiently small. This proves
\eqref{eq:stability} for $Z$. The tensor inputs now belong to
$L^\infty L^2$. The linear heat energy estimate gives
$Z\in C L^2\cap L^2H^1$ and $\partial_tZ\in L^2H^{-1}$, hence
energy equality.

It remains to identify the solution just constructed. Put $d=W-Z$
and $B(a,b,c)=\int_{\R^3}(a\cdot\nabla)b\cdot c$.
Testing the two equations against one another and combining with
their energy relations gives
\begin{align*}
 \tfrac12\|d(t)\|_2^2+\int_0^t\|\nabla d\|_2^2
 &\le\int_0^t\big(B(W,W,Z)+B(Z,Z,W)\big)\\
 &\quad-\int_0^t\langle d\otimes h_r+h_r\otimes d,\nabla d\rangle .
\end{align*}
For the cross test, mollify both velocities in space. The same
time differentiation as in \eqref{eq:energy} applies to their
$L^2$ pairing. To remove the mollifiers, observe that
$W\in L^{8/3}L^4$ and $\nabla W\in L^2L^2$ give
$(W\cdot\nabla)W\in L^{8/7}L^{4/3}$, which pairs with $Z\in L^8L^4$.
The other terms pass by the energy bounds and $Z\otimes Z\in L^2L^2$.
The common $D_r,G_r$ terms cancel.

At almost every time, skew symmetry in the last two entries gives
$B(W,W,Z)+B(Z,Z,W)=B(d,d,Z)$. We retain both terms involving $h_r$
since it need not be solenoidal. The integrand is bounded above by
\[
 (\|Z\|_4+2\|h_r\|_4)\|d\|_4\|\nabla d\|_2
 \le \tfrac12\|\nabla d\|_2^2+
 C(\|Z\|_4^8+\|h_r\|_4^8)\|d\|_2^2 .
\]
Gronwall's inequality gives $W=Z$, including the endpoint by weak
continuity. Admissible starting times approaching the endpoint from
below now have strongly convergent $L^2$ traces. Passing to the
limit in \eqref{eq:energy} proves admissibility there.
\end{proof}

\section{Returns and the loss of Serrin regularity}\label{s:iter}

\subsection{A finite collection of initial fields}

Choose $A\in C^\infty_{c,\sigma}(\R^3)\cap\cA$ by density.
For a small $\eta_0>0$ and finitely many $\mu_i\in K$ we have
\begin{equation}\label{eq:entry}
 K=\bigcup_{i=1}^{J_0}K_i,\qquad
 K_i=\{\nu\in K:\dist_E((\mu_i/\nu)A,E\setminus\cA)>2\eta_0\}.
\end{equation}
Indeed take $2\eta_0<\dist_E(A,E\setminus\cA)$ and use compactness
on the cover obtained by allowing every $\mu\in K$.
Inside each $B_j$ choose $J_0$ small balls $B_{ji}$ with centers
$x_{ji}$, all closures pairwise disjoint, including across distinct
targets. This is possible even for overlapping targets by first
choosing distinct points. Fix cutoffs and annuli as in
Section~\ref{s:ann} in each small ball. The initial field is
\begin{equation}\label{eq:bubble}
 B_\lambda^{\,0}(x)=\sum_{j,i}\frac{\mu_i}{\lambda}
 A\left(\frac{x-x_{ji}}{\lambda}\right).
\end{equation}
For small $\lambda$ each summand is supported where its cutoff is
one and away from every enlarged annulus. In particular,
$\|B_\lambda^{\,0}\|_2^2=\lambda\|A\|_2^2\sum_{j,i}\mu_i^2$.

We record exactly how accurately the data must be prepared.
Assume a fixed bound on $\|u_0\|_2+\|f\|_2$ and, with a fixed $C_0$,
\begin{align}
 \max_{j,i}\big(\|u_0\|_{C^{\alpha_0}(\overline{J'_{ji}})}
           +\|f\|_{L^\infty(B_{ji})}\big)&\le C_0\lambda^{-1/16},
       \label{eq:nbhd}\\
 \lambda^{1/4}\max_{j,i}\|u_0-B_\lambda^{\,0}\|_{L^4(B_{ji})}
       &<\eps_0 .\label{eq:entryerr}
\end{align}
Here $\eps_0$ is small depending on $K$ and $\eta_0$.
On $0<s<S_0=\min(1,\nu_-\tau)$, the energy inequality gives
$\|u\|_{L^\infty L^2}\le\|u_0/\nu\|_2+S_0\|F\|_2$ and bounds
$\|\nabla u\|_{L^2L^2}$. Thus \eqref{eq:budget} holds uniformly.

Fix a target $j$, a viscosity $\nu$ and a solution. For now assume
\eqref{eq:sign} in this target. Take $i$ with $\nu\in K_i$ and denote
the corresponding center and cutoff by $x_0,\chi$.
By \eqref{eq:corr} and \eqref{eq:entryerr},
\begin{equation}\label{eq:launch}
 \|\res_{\lambda,x_0}w(0)-(\mu_i/\nu)A\|_4
 \le \eps_0/\nu_-+C\lambda^{1/4}<\eta_0 .
\end{equation}
Only the initial fields have been added. All subsequent interactions
are present in \eqref{eq:global}.

\subsection{Iteration from the actual velocity}

Start with $s_0=0$, $x^{(0)}=x_0$, $r_0=\lambda$. By
\eqref{eq:entry} and \eqref{eq:launch},
$g_0=\res_{r_0,x^{(0)}}w(s_0)\in\cA$. Given
$g_n=\res_{r_n,x^{(n)}}w(s_n)\in\cA$, put
\begin{equation}\label{eq:iteration}
 r_{n+1}=ar_n,\qquad
 s_{n+1}=s_n+r_n^2\theta(g_n),\qquad
 x^{(n+1)}=x^{(n)}+r_n y(g_n).
\end{equation}
Choose $\lambda$ with $\theta_+\lambda^2/(1-a^2)<\lambda<S_0$.
Lemma~\ref{lem:stability} with $B_0=\theta_+$ and zero initial
difference gives
\begin{equation}\label{eq:compare}
 \sup_{0\le t\le\theta(g_n)}
 \|\res_{r_n,x^{(n)}}w(s_n+r_n^2t)-S_tg_n\|_4\le C r_n^{1/4}.
\end{equation}
After the next change of scale the error is at most
$Ca^{1/4}r_n^{1/4}<\eta$ for a single sufficiently small choice of
$\lambda$. Thus $g_{n+1}\in\cA$ by \eqref{eq:room}, and $s_{n+1}$
is admissible. Errors from earlier visits do not enter the initial
difference at this step. Also, the equation for $w$ is on all of
$\R^3$, so this comparison needs no restriction on the successive
centers.

It follows that $w$ is mild on every compact subinterval of $[0,T)$,
where $T=\lim s_n\in(0,\lambda)$. For $s_n\le s\le s_{n+1}$ we have
\[
 \frac{\theta_-a^2}{1-a^2}r_n^2\le T-s\le
 \frac{\theta_+}{1-a^2}r_n^2 .
\]
Consequently
\begin{equation}\label{eq:rate}
 \|w(s)\|_4+\|v(s)\|_4\le C(T-s)^{-1/8},\qquad
 \|w(s_n)\|_4\ge m r_n^{-1/4}\longrightarrow\infty .
\end{equation}
The upper estimate for $v$ uses \eqref{eq:coefs}. We next extract
from these two facts a lower bound valid between successive visits.

\subsection{A frequency band on every late slice}\label{s:probe}

At time $s$ put $r=\sqrt{T-s}$. If the heat evolution of the
rescaled slice were very small after a short fixed time, then on
the remainder of the unit interval the nonlinearity could be treated
as a perturbation of that heat evolution. This would contradict
\eqref{eq:rate}. The advantage of using the heat evolution is that
one can then discard both extremes of the frequency range.

\begin{lemma}\label{lem:cost}
There are $0<\alpha_1<\beta_1$ and a smooth multiplier $m_1$ supported
in $\{\alpha_1\le|\xi|\le\beta_1\}$ such that for almost every $s$
sufficiently close to $T$ from below,
\begin{equation}\label{eq:probe}
 \|m_1(D)\res_{r,0}v(s)\|_\infty\ge c>0,\qquad r=\sqrt{T-s}.
\end{equation}
Here $m_1(D)$ acts by multiplication by $m_1(\xi)$ on the Fourier side.
\end{lemma}
\begin{proof}
Write $W(t)=\res_{r,0}w(s+r^2t)$ for $0\le t<1$ and
$B(t)=e^{t\Delta}W(0)$. Then $\sup_t\|B(t)\|_4\le M_0$ uniformly by
\eqref{eq:rate}, whereas $\sup_{t<1}\|W(t)\|_4=\infty$.
Suppose $\|B(\delta)\|_\infty\le\eps$ for some $0<\delta<1$.
The same bound holds at every later time. Put
$X=X(b)=\sup_{0\le t\le b}\|W(t)-B(t)\|_4$, $b<1$.
The mild equation and \eqref{eq:zoom} give
\begin{equation}\label{eq:bootstrap}
 X\le C\delta^{1/8}(M_0+X)^2+C\eps(M_0+2X)
       +CX^2+Cr^{1/4}(1+M_0+X).
\end{equation}
Indeed, for integration times below $\delta$, the integral of the
kernel $(t-\sigma)^{-7/8}$ over any such segment is at most
$8\delta^{1/8}$. At later times expand $W=B+(W-B)$. Each product
containing $B$ is controlled in $L^4$ by using one $L^\infty$
factor and the estimate
$\|e^{t\Delta}\PV\Div\|_{4\to4}\le Ct^{-1/2}$.
For the square of the difference and the coefficient terms use
\eqref{eq:heat}.

Choose $x>0$ with $Cx^2<x/4$. Fix $\delta$ and then $\eps$
sufficiently small that the right side of \eqref{eq:bootstrap} at
$X=x$ is strictly less than $x$ for all small $r$. Continuity from
$X(0)=0$ would give $X(b)<x$ for every $b<1$. This is impossible.
Thus $\|e^{\delta\Delta}W(0)\|_\infty>\eps$ for every sufficiently
late slice.

The heat multiplier $e^{-\delta|\xi|^2}$ can be approximated by
smooth annular multipliers in operator norm from $L^4$ to $L^\infty$.
For a smooth low pass at radius $\alpha_1$ the kernel has
$L^{4/3}$ norm $O(\alpha_1^{3/4})$, and composition with heat
preserves this estimate. A smooth high-frequency tail of the heat
multiplier tends to zero in the Schwartz topology as the upper
radius grows. Choose the two cutoffs to lose at most $\eps/2$.
Finally $\|\res_{r,0}h(s)\|_4\le Cr^{1/4}$ and the retained multiplier
is bounded from $L^4$ to $L^\infty$. This proves \eqref{eq:probe}.
\end{proof}

The kernel of $m_1(D)$ belongs to every $L^{q'}$, $1/q+1/q'=1$.
It follows that
\begin{equation}\label{eq:cost}
 \|\chi u(s)\|_q\ge c_q(T-s)^{-(1-3/q)/2}\qquad(3<q\le\infty).
\end{equation}
For a critical pair in \eqref{eq:serrin} the $p$th power of the
right side is a positive multiple of $(T-s)^{-1}$.

\begin{proposition}\label{prop:insert}
Under \ret, data satisfying \eqref{eq:nbhd}--\eqref{eq:entryerr}
and the fixed $L^2$ bound above satisfy \eqref{eq:serrin} for every
$\nu\in K$ and every Leray--Hopf solution, provided $\lambda$ and
$\eps_0$ are sufficiently small. For solutions satisfying \eqref{eq:sign}
in a target the construction gives \eqref{eq:rate} and \eqref{eq:probe} there.
\end{proposition}
\begin{proof}
If even one critical pair gave local membership in one target,
the second argument for \eqref{eq:sign} would apply there.
The iteration would then give \eqref{eq:cost}, a contradiction
on a compact subcylinder containing $\supp\chi$ and the time $T$.
The change of units \eqref{eq:units} preserves divergence of the
integral. Under \eqref{eq:sign} the iteration applies directly,
including for suitable solutions. All choices before the iteration
were uniform in the viscosity and the solution.
\end{proof}

\section{The probability of the obstruction in a fixed ball}\label{s:prob}

The squared norm of a coefficient vector is
$\|u_0\|_2^2+\|f\|_2^2$. To prove the lower bound we will put
\eqref{eq:bubble} into the first $N$ modes at a length just large
enough for these modes to resolve it. The upper bound will use the
largest possible amplification of a unit coefficient vector by
short-time Stokes evolution.

\subsection{Interior estimates and spectral localization}\label{s:gauss}

Write $\Lambda_N$ for the $N$th eigenvalue of $\mathsf A$ and
$\Pi_N$ for the projection onto the first $N$ eigenvectors. We have
\begin{equation}\label{eq:eig}
 cN^{2/3}\le\Lambda_N\le CN^{2/3}.
\end{equation}
For the lower bound, enlarge the form domain to $H^1_0(\Om)^3$
and count the eigenvalues of three copies of the scalar Dirichlet
Laplacian on the cube. For the upper bound, fit $N$ disjoint balls
of radius $c_0N^{-1/3}$ inside $\Om$. Scaled copies of a fixed
nonzero smooth solenoidal field supported in the unit ball span
a space on which every Rayleigh quotient is at most $CN^{2/3}$.

Fix a closed cube $D\Subset\Om$ containing all the small balls
$\overline B_{ji}$ in its interior. For a smooth interior cutoff
$\zeta$ equal to one near $D$,
\begin{equation}\label{eq:elliptic}
 \|\zeta b\|_{H^4(\R^3)}
 \le C_\zeta\sum_{j=0}^2\|\mathsf A^j b\|_2
 \qquad (b\in D(\mathsf A^2)).
\end{equation}
Indeed the form identity tested on curls gives in the interior
\[
 -\Delta\curl b=\curl\mathsf A b,\qquad
 -\Delta b=\curl\curl b .
\]
On successively smaller sets the first Poisson estimate gives
$\curl b$ in $H^1$ from $\curl b$ and the right side in $H^{-1}$,
and the second gives $b$ in $H^2$. Apply this also to $\mathsf A b$,
then repeat the two estimates for $b$ to gain two more derivatives.
The same argument iterated gives interior smoothness of all modes.
No elliptic estimate at a corner is needed.

\begin{lemma}[Preparation in the first modes]\label{lem:prepare}
For a suitable $\lambda\asymp N^{-1/3}$ there are velocities
$b_N\in\Pi_N L^2_\sigma(\Om)$ such that, for all large $N$,
\begin{equation}\label{eq:prepare}
 \|b_N\|_2^2\le C\lambda,\quad
 \lambda^{1/4}\|b_N-B_\lambda^{\,0}\|_4<\eps_0/2,\quad
 \max_{j,i}\|b_N\|_{C^1(\overline{J'_{ji}})}=o(1).
\end{equation}
\end{lemma}
\begin{proof}
Let $Q=c_1N^{1/3}<\sqrt{\Lambda_{N+1}}$ by \eqref{eq:eig} and put
$\lambda=\kappa/Q$. Choose a real even function
$\psi\in C_c^\infty((-1,1))$ equal to one near zero and set
\[
 b_N=\psi(\sqrt{\mathsf A}/Q)B_\lambda^{\,0}.
\]
The strict spectral cutoff handles multiplicities. On compactly
supported smooth solenoidal fields $\mathsf A=-\Delta$, including
under iteration, by the form identity. In particular for every
integer $m\ge1$ and $j=0,1$,
\[
 \|\mathsf A^{m+j/2}B_\lambda^{\,0}\|_2
 \le C_m\lambda^{1/2-2m-j}.
\]
For $j=1$ use $\|\mathsf A^{1/2}b\|_2=\|\nabla b\|_2$.
Since $|1-\psi(t)|\le C_m |t|^{2m}$, spectral calculus bounds
$\|\mathsf A^{j/2}(b_N-B_\lambda^{\,0})\|_2$ by
$C_m\kappa^{-2m}\lambda^{1/2-j}$. Interpolation between $L^2$
and $L^6$ proves the middle estimate in \eqref{eq:prepare} on
choosing $\kappa$ large. The first follows from $L^2$ boundedness.

The last estimate requires spatial separation. Let $d_0>0$ be
smaller than the distances from the supports of the insertions
to the walls and to all the closed enlarged annuli, uniformly for
large $N$. For $|t|\le d_0$, the free vector wave with displacement
$B_\lambda^{\,0}$ and zero initial speed remains compactly supported
in $\Om$ by finite propagation speed. It remains solenoidal and
therefore solves the abstract wave equation for $\mathsf A$.
Uniqueness identifies it with
$\cos(t\sqrt{\mathsf A})B_\lambda^{\,0}$ on this interval.
This argument uses the special initial field only up to the time
at which the free wave can reach the boundary.

By Fourier inversion $b_N$ is an integral of
$\cos(t\sqrt{\mathsf A}/Q)B_\lambda^{\,0}$ against a Schwartz
function of $t$. The part with $|t|\le d_0Q$ vanishes on the annuli.
For any $M>0$ the rest has $D(\mathsf A^2)$ graph norm bounded by
\[
 C_M Q^{-M}\|B_\lambda^{\,0}\|_{D(\mathsf A^2)}
 \le C'_M Q^{-M}\lambda^{-7/2}.
\]
Use \eqref{eq:elliptic} and $H^4\hookrightarrow C^1$ to conclude.
\end{proof}

\subsection{The lower bound}

We first estimate a random perturbation in the interior. Let
$Z_N=\sum_{j\le N}g_j e_j$ with independent standard normal $g_j$.

\begin{lemma}\label{lem:random}
With probability at least $3/4$ for large $N$,
\begin{equation}\label{eq:random}
 \|Z_N\|_2\le C\sqrt N,\qquad
 \|\nabla^j Z_N\|_{L^\infty(D)}
 \le C_D N^{1/2+j/3}\sqrt{\log N}\quad(j=0,1).
\end{equation}
\end{lemma}
\begin{proof}
For $b$ in the first $N$ modes split the Fourier inversion of
$\zeta b$ at $Q_0=(1+\Lambda_N)^{1/2}$. For $j=0,1,2$,
Cauchy--Schwarz and \eqref{eq:elliptic} give
\[
 \|\nabla^j b\|_{L^\infty(D)}
 \le C\big(Q_0^{j+3/2}\|\zeta b\|_2+
      Q_0^{j+3/2-4}\|\zeta b\|_{H^4}\big)
 \le C_D N^{1/2+j/3}\|b\|_2 .
\]
By duality in the coefficient vector this bounds the standard deviation
of each component of $\nabla^j Z_N(x)$ by $C_D N^{1/2+j/3}$.
Apply the Gaussian tail bound on a grid in $D$ of mesh comparable to
$N^{-1}$. A union bound over $O_D(N^3)$ points and the components
for $j=0,1$ gives the stated estimates on the grid with failure
probability at most $1/8$. Markov's inequality gives the $L^2$
bound with failure probability at most $1/8$. On that event the
deterministic derivative estimate of order $j+1$ times the mesh
is $O_D(N^{(j+1)/3})$, which is absorbed in \eqref{eq:random}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:prob}]
Let $c_N$ denote the coefficient vector of the pair $(b_N,0)$
constructed in Lemma~\ref{lem:prepare}. Write $b_z,f_z$ for the
fields corresponding to a perturbation $z\in\R^{2N}$. Set
\begin{equation}\label{eq:smallpert}
 \cQ_N=\big\{c_N+z\in D_N(R):
 \|b_z\|_{C^{\alpha_0}(D)}+\|f_z\|_{L^\infty(D)}
 <\lambda^{-1/16}\big\}.
\end{equation}
This set is open and contains $c_N$ for all large $N$.
On it the total $L^2$ norm is controlled by the radius.
The annular estimate in \eqref{eq:prepare} gives \eqref{eq:nbhd}
and the perturbation adds at most $C_D\lambda^{1/4-1/16}$ to
\eqref{eq:entryerr}. Thus Proposition~\ref{prop:insert} applies.

To estimate volume, take two independent Gaussian lists and divide
the pair by its Euclidean length. The result is a uniform direction
$\omega$ in $\R^{2N}$. With probability at least $1/2-o(1)$ the
length is at least $\sqrt N$ and \eqref{eq:random} holds for both
lists. Interpolating the two derivative estimates and dividing by
the length gives
\[
 \|b_\omega\|_{C^{\alpha_0}(D)}+\|f_\omega\|_{L^\infty(D)}
 \le C_D N^{\alpha_0/3}\sqrt{\log N}
 =o(\lambda^{-1/16}).
\]
Here $\alpha_0=1/32$ and $\lambda\asymp N^{-1/3}$. The directions
satisfying this bound form an antipodally symmetric set. A fixed
positive fraction of all directions therefore satisfy the bound
and $\langle\omega,c_N\rangle\le0$.

For each such direction, all $z=t\omega$ with
$0<t<\sqrt{R^2-|c_N|^2}$ give $c_N+z\in\cQ_N$. Translation preserves
volume. On the open ball $D_N(R)$ the infimum of the Gaussian
density is $e^{-R^2/2}$ times its maximum. Hence for some $c_2>0$,
\[
 \frac{\gamma_{2N}(\cQ_N)}{\gamma_{2N}(D_N(R))}
 \ge c_2 e^{-R^2/2}\left(1-\frac{|c_N|^2}{R^2}\right)^N
 \ge \exp(-C N^{2/3}),
\]
since $|c_N|^2\le C\lambda$. Removing the subspace of zero force
does not affect this estimate.
\end{proof}

\subsection{Small linear evolutions}

For the upper bound it suffices to produce one energy solution in
$L^8(0,\tau;L^4(\Om))$ for one $\nu\in K$ outside a small Borel
set. Fix $\nu=\nu_-$ and use physical time in this subsection.
Define
\[
 H(b)=\sup_{s>0}s^{1/8}\|e^{-s\mathsf A}b\|_4,\qquad
 \Phi_N(\mathbf a,\mathbf b)=H(u_0)+H(f).
\]

\begin{lemma}\label{lem:small}
There exists $\delta>0$ independent of $N$ such that
$\Phi_N<\delta$ implies the existence of a Leray--Hopf solution
in $C([0,\tau];L^4(\Om))$.
\end{lemma}
\begin{proof}
Write $S^\nu(t)=e^{-\nu t\mathsf A}$.
The form identity and Sobolev interpolation give
$\|S^\nu(t)\|_{2\to4}\le C_\nu t^{-3/8}$. For a tensor $D$ interpret
$\mathbb P_\Om\Div D$ by its pairing
$-\langle D,\nabla b\rangle$ with solenoidal form-domain fields.
Duality and $\|\nabla S^\nu(t)\|_{2\to2}\le C_\nu t^{-1/2}$,
followed by the $L^2$ to $L^4$ estimate on the other half of the
interval, give
\[
 \|S^\nu(t)\mathbb P_\Om\Div D\|_4\le C_\nu t^{-7/8}\|D\|_2 .
\]
Write $X$ for the weighted space with norm $\|b\|_X=\mathop{\rm ess\,sup}_{0<t<\tau}
t^{1/8}\|b(t)\|_4$ and let $Y=L^\infty(0,\tau;L^4)$.
The bilinear term
\[
 \mathcal B(b,c)(t)=\int_0^t S^\nu(t-s)\mathbb P_\Om
                  \Div(b\otimes c)(s)\dd s
\]
maps $X\times X$ to $X$ and $X\times Y$ to $Y$ boundedly.
Indeed the integrals of $(t-s)^{-7/8}s^{-1/4}$ and
$(t-s)^{-7/8}s^{-1/8}$ are constant multiples of $t^{-1/8}$ and
$1$, respectively. The linear term
\[
 L(t)=S^\nu(t)u_0+\int_0^t S^\nu(s)f\dd s
\]
satisfies $\|L\|_X\le\nu^{-1/8}(1+8\tau/7)\Phi_N$.

For small $\delta$ the iteration $U_{j+1}=L-\mathcal B(U_j,U_j)$
from $U_0=L$ converges in $X$ with $\|U_j\|_X\le 2\|L\|_X$.
The weight in $X$ alone would allow a logarithmic divergence of the
eighth power. Here $L\in Y$ because both inputs are finite sums,
and the mixed estimate gives
$\|U_{j+1}\|_Y\le\|L\|_Y+\tfrac12\|U_j\|_Y$ after reducing $\delta$.
Convergence in $X$ gives convergence in $L^\infty([\eps,\tau];L^4)$
for each $\eps>0$, so the uniform $Y$ bound passes to $U$.
The kernel $(t-s)^{-7/8}$ is integrable and the
semigroup is strongly continuous away from $s=t$, so the mild
formula gives $U\in C([0,\tau];L^4)$. Since $U\otimes U\in L^2L^2$,
linear form estimates give $U\in C L^2_\sigma\cap L^2H^1_{0,\sigma}$
with time derivative in the $L^2$ space of the dual form domain.
Testing against $U$ gives energy equality. If a global solution
is required, concatenate at $\tau$ with a Leray--Hopf solution
from the strong $L^2$ trace there.
\end{proof}

\subsection{The upper bound}

The norm of the linear evolution on an arbitrary unit vector and
its size on a random unit vector play different roles. For the first,
\eqref{eq:eig} and the form identity give
\[
 \|e^{-s\mathsf A}\Pi_N\|_{2\to4}
 \le C\min(N^{1/4},s^{-3/8}).
\]
Multiplication by $s^{1/8}$ and optimization at $s=N^{-2/3}$
show that $\Phi_N$ is $CN^{1/6}$-Lipschitz in the Euclidean norm.

\begin{lemma}\label{lem:mean}
For a standard Gaussian vector $G$ in $\R^{2N}$,
$\mathbb E\Phi_N(G)\le C N^{5/12}$.
\end{lemma}
\begin{proof}
We need the heat evolution and its time derivative. Take
$T_s=e^{-s\mathsf A}\Pi_N$ or $T_s=s\mathsf A e^{-s\mathsf A}\Pi_N$.
In either case,
\[
 \|T_s\|_{2\to2}\le C,\qquad
 \|\nabla T_s\|_{2\to2}\le Ch,\qquad h=\min(N^{1/3},s^{-1/2}).
\]
Extend the output by zero, which preserves the gradient bound
because the trace vanishes. On a dyadic Fourier shell
$P_Q=P_{[Q,2Q)}$, $Q=2^j$, $j\in\mathbb Z$, we have
$\|P_QT_s\|_{2\to2}\le C b_Q$, where $b_Q=\min(1,h/Q)$.
The function $\rho_Q=\sum_{i\le N}|P_QT_s e_i|^2$ satisfies
\[
 \|\rho_Q\|_1\le CNb_Q^2,\qquad
 \|\rho_Q\|_\infty\le C Q^3 b_Q^2.
\]
For the second bound use Fourier inversion on the shell to bound
point evaluation on a unit linear combination by $C Q^{3/2}b_Q$,
then take the squared dual norm for each component. Gaussian fourth
moments give $\mathbb E|P_QT_s Z_N(x)|^4\le C\rho_Q(x)^2$. Therefore
\[
 \mathbb E\|T_s Z_N\|_4
 \le C\sum_Q\|\rho_Q\|_2^{1/2}
 \le C N^{1/4}\sum_Q Q^{3/4} b_Q
 \le C N^{1/4}h^{3/4}.
\]
The sum converges absolutely in $L^4$ almost surely and agrees
with the $L^2$ limit.

On $[s,2s]$ bound the supremum of the heat evolution by the norm
at $s$ plus the integral of the norm of its derivative. The second
choice of $T_s$ gives the same expected bound for this integral.
After multiplication by $(2s)^{1/8}$, summing over dyadic $s>0$
costs at most
\[
 C N^{1/4}\sum_s s^{1/8}\min(N^{1/4},s^{-3/8})
 \le C N^{5/12}.
\]
Both geometric sums are controlled by the terms at $s\asymp N^{-2/3}$.
Apply the estimate to each list.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{th:gauss}]
Take $\mathcal U_N=D_N(R)\cap\{\Phi_N\ge\delta\}$, with $\delta$
from Lemma~\ref{lem:small}. This is Borel by the Lipschitz estimate.
For any pair in the ball outside $\mathcal U_N$, that lemma at
$\nu_-$ gives a solution satisfying the Serrin condition with
$(p,q)=(8,4)$ in every target. Thus $\mathcal E_N\subseteq\mathcal U_N$.
The Gaussian concentration bound for
an $L_0$-Lipschitz function $\Phi$ is
\[
 \Pr\{\Phi(G)-\mathbb E\Phi(G)\ge t\}
 \le \exp(-2t^2/(\pi^2 L_0^2))\qquad(t>0).
\]
To see this, take an independent copy $G'$ and put
$G_\theta=G'\cos\theta+G\sin\theta$. For smooth $\Phi$ and $b>0$,
two applications of Jensen's inequality give
\begin{align*}
 \mathbb E e^{b(\Phi(G)-\mathbb E\Phi(G))}
 &\le \mathbb E e^{b(\Phi(G)-\Phi(G'))}\\
 &\le \frac2\pi\int_0^{\pi/2}\mathbb E
 \exp\!\left(\frac{\pi b}2\nabla\Phi(G_\theta)\cdot\dot G_\theta\right)
 \dd\theta
 \le e^{\pi^2 b^2L_0^2/8}.
\end{align*}
The last step uses that $\dot G_\theta$ is a standard Gaussian
independent of $G_\theta$. Smooth approximation preserves the
Lipschitz bound. Exponential Markov inequality and optimization in
$b$ give the claim.

By Lemma~\ref{lem:mean} the mean is $o(\sqrt N)$. Hence
\[
 \Pr\{\Phi_N(G)\ge(\delta/R)\sqrt N\}
 \le \exp(-cN^{2/3}).
\]
By homogeneity the ray through $\omega$ meets $\mathcal U_N$ exactly
when $\Phi_N(\omega)>\delta/R$, a Borel condition on the sphere. The Gaussian radius
is independent of direction and is at least $\sqrt N$ with probability
tending to one. Thus the fraction of such directions is at most
$2\exp(-cN^{2/3})$. Conditioning on the ball leaves the direction
uniform. Decreasing $c$ proves the result.
\end{proof}

In particular, under \ret, the volume of the ball and Stirling's
formula give
\[
 \log\gamma_{2N}(\cQ_N)
 =-N\log N+N\big(1+\log(R^2/2)\big)+O(N^{2/3}).
\]
Indeed $\gamma_{2N}(D_N(R))$ lies between $e^{-R^2/2}(R^2/2)^N/N!$
and $(R^2/2)^N/N!$. Dividing by this probability isolates the
$N^{2/3}$ scale.

\section{Dissipation in frequency and in space}\label{s:bands}

Fix a solution as in Theorem~\ref{th:tail}. Choose $i$ with
$\nu\in K_i$ in \eqref{eq:entry}. Use the cutoff $\chi$ in the
corresponding ball $B_{ji}$ of Section~\ref{s:iter} and the time
$T=\lim_n s_n$ from \eqref{eq:iteration}. This time need not be the
first singular time in the cube. Constants in this section may depend
on the solution and cutoff.

\subsection{Backward singular points}

Call $z\in\supp\chi$ backward singular at $T$ if $u$ is essentially
unbounded in every $(T-b^2,T)\times B_b(z)$ for small $b>0$.
There is at least one such point by \eqref{eq:cost} and compactness.
Every such point has a neighborhood on which $\chi=1$, since the
transition and the outer edge of the support lie in the interior
of the annulus controlled by Lemma~\ref{lem:ann}.

\begin{proposition}\label{prop:points}
There are only finitely many backward singular points at $T$ in
$\supp\chi$. For each such $z$ there is $R_1>0$ such that
\begin{equation}\label{eq:cyl}
 \int_{T-\ell^2}^T\int_{B_{R_1\ell}(z)}|\nabla u|^2\dd x\dd s
 \asymp\ell
\end{equation}
for all sufficiently small $\ell>0$.
\end{proposition}
\begin{proof}
Put $b_\ell(t,y)=\ell u(T+\ell^2t,z+\ell y)$.
For each fixed $A\ge2$ and all small enough $\ell$,
\begin{equation}\label{eq:spatial}
 \|b_\ell(t)\|_{L^4(B_A)}\le C(-t)^{-1/8}\quad(-1<t<0),
 \qquad
 \|b_\ell\|_{L^3((-1,0);L^4(B_2))}\ge c .
\end{equation}
The first bound follows from \eqref{eq:rate} because $\chi=1$ on
$B_{A\ell}(z)$, with $C$ independent of $A$. The second follows
from Section~\ref{s:kwon} with $d=3$ since the scaled force is
$O(\ell^3)$ and boundedness on $Q_{1/2}$ is impossible.
In particular each such point accounts for a fixed positive amount
of the rescaled integral of $|v|^4$. For any finite list of distinct
points the balls $B_{2\ell}(z)$ are disjoint for small $\ell$, and
\[
 \ell^{-1}\int_{T-\ell^2}^T\|v(s)\|_4^4\dd s\le C
\]
by \eqref{eq:rate}. This bounds the cardinality of the list.

For $f(t)=\|b_\ell(t)\|_{L^4(B_2)}$ the first bound gives
$\|f\|_4\le C$ and the second gives $\|f\|_3\ge c$. Thus
$\|f\|_2\ge\|f\|_3^3/\|f\|_4^2\ge c'>0$.
The spatial mean over $B_A$ has $L^2_tL^4(B_2)$ norm at most
$C A^{-3/4}$. Choose $A=R_1$ large enough to make this less than
$c'/2$. Subtract the mean and use Sobolev--Poincar\'e on the fixed
ball $B_{R_1}$ to obtain a positive lower bound for
$\|\nabla b_\ell\|_{L^2((-1,0)\times B_{R_1})}$. Scaling back gives
the lower bound in \eqref{eq:cyl}.

For the upper bound apply the decomposition of Section~\ref{s:kwon}
at scale $r=2R_1\ell$ to $b_r$. The first estimate of
\eqref{eq:spatial} bounds $b_r$ in $L^4L^4(B_2)$. The estimates
leading to \eqref{eq:ksum} use only spatial bounds and products
in time. With time exponent four they give, without any smallness
assumption,
\[
 \|V\|_{L^4L^4}+\|H\|_{L^4 W^{1,\infty}}
 +\|q\|_{L^2L^2}+\|g\|_{L^2L^\infty}\le C
 \quad\text{on }Q_1 .
\]
Test \eqref{eq:lei} with a nonnegative spatial cutoff equal to one
on $B_{1/2}$ and a time cutoff rising from zero to one before
$-1/4$. Cut it off again just before zero. The final time derivative
has favorable sign, and the displayed norms bound all other terms
after integration by parts. Passing to the limit gives
$\|\nabla V\|_{L^2(Q_{1/2})}\le C$. The gradient of $H$ is already
controlled. The resulting cylinder contains the one in
\eqref{eq:cyl} after scaling back, with cost $O(r)=O(\ell)$.
\end{proof}

\subsection{The contribution of a single band}

Let $r=\sqrt{T-s}$. Plancherel and Cauchy--Schwarz on the fixed
support of $m_1$ in Lemma~\ref{lem:cost} give
\[
 c\le\|m_1(D)\res_{r,0}v(s)\|_\infty
 \le C\|P_{[\alpha_1,\beta_1]}\res_{r,0}v(s)\|_2
 = C r^{-1/2}\|P_{[\alpha_1/r,\beta_1/r]}v(s)\|_2 .
\]
If $\ell^2/2\le T-s\le\ell^2$, the last band is contained in
$I_\ell$ for $\alpha=\alpha_1$, $\beta=\sqrt2\,\beta_1$.
On that half-window the squared $L^2$ norm in $I_\ell$ is at least
$c\ell$. Multiplying by $\alpha^2/\ell^2$ and integrating proves the
lower bound in \eqref{eq:band}. With $\ell=\alpha/k$ this also
proves the lower bound in \eqref{eq:tail}.

\subsection{The contribution of earlier times}

We prove an upper bound on the entire tail. Write
\[
 I(k)=\int_0^T\|\nabla P_{\ge k}w(s)\|_2^2\dd s .
\]
The finite-mode initial data belong to the form domain, so
$w(0)\in H^1$ by \eqref{eq:corr}. By \eqref{eq:rate},
$v\otimes v\in L^2L^2$ up to $T$. Apply the linear energy estimate
to \eqref{eq:global} projected onto $|\xi|\ge k$, first up to
any $t<T$ and then by monotone convergence as $t\uparrow T$.
No strong trace at $T$ in $L^4$ is needed. Since
$D_*\in L^2H^1$, the initial squared norm and the integrated squared
norm of $P_{\ge k}D_*$ are $O(k^{-2})$. The pairing with $G$ costs
at most $k^{-1}\|G\|_2\|\nabla P_{\ge k}w\|_2$. Thus
\begin{equation}\label{eq:hfen}
 I(k)\le Ck^{-2}+C\int_0^T\|P_{\ge k}(v\otimes v)\|_2^2\dd s .
\end{equation}
Here it matters that we kept $v\otimes v$ in the equation.
All other tensor terms in this form have a square-integrable
derivative.

Fix $A_*>1$ for the moment. On the interval
$T-A_*/k^2<s<T$, the last integral costs at most
$C\int_0^{A_*/k^2}t^{-1/2}\dd t=2C\sqrt{A_*}/k$ by \eqref{eq:rate}.
Earlier, at least one factor in the product must carry high
frequencies. To see this without applying a sharp projection on
$L^4$, take a smooth low pass $v_l$ supported in $|\xi|\le k/3$
and agreeing with $v$ in Fourier space on $|\xi|\le k/4$.
Then $P_{\ge k}(v_l\otimes v_l)=0$ and
$\|v_l\|_4\le C\|v\|_4$. Interpolating between $L^2$ and $L^6$ gives
\begin{align*}
 \|P_{\ge k}(v\otimes v)\|_2
 &\le C\|v\|_4\|v-v_l\|_4\\
 &\le C(T-s)^{-1/8}k^{-1/4}\|\nabla P_{\ge k/4}v\|_2 .
\end{align*}
Indeed the $L^2$ factor in the interpolation gains $k^{-1}$
to the power $1/4$. After squaring, the coefficient on the earlier
interval is at most $C A_*^{-1/4}$. Since $h\in L^2H^2$,
$\int_0^T\|\nabla P_{\ge k/4}h\|_2^2\dd s\le Ck^{-2}$.
Substitution into \eqref{eq:hfen} gives
\begin{equation}\label{eq:rec}
 I(k)\le C_{A_*}k^{-1}+C A_*^{-1/4}I(k/4)
\end{equation}
for all sufficiently large $k$, with $C$ independent of $A_*$.
Choose $A_*$ so that $4C A_*^{-1/4}<1/2$. Multiplication by $k$
and iteration down to a bounded frequency range now give
$I(k)\le C'/k$, using the energy bound at the last step.
Subtracting $h$ gives the same estimate for $v$. This proves
\eqref{eq:tail}, and the inclusion $I_\ell\subset[\alpha/\ell,\infty)$
gives the remaining bound in \eqref{eq:band}.

The same orders hold if the gradient is taken before localization.
For any interval $I\subset[k,\infty)$, Plancherel gives on
$(0,T)\times\R^3$
\[
 \|\nabla P_I v-P_I(\chi\nabla u)\|_{L^2_{s,x}}
 \le k^{-1}\|\nabla(u\otimes\nabla\chi)\|_{L^2_{s,x}}=O(k^{-1}).
\]
The energy bounds control the last norm. In \eqref{eq:tail} the
leading norm is of order $k^{-1/2}$, and the same comparison applies
to \eqref{eq:band} with $k=\alpha/\ell$, even on the shorter time
interval. Frequency projection itself need not preserve spatial
support.

\subsection{The borderline Sobolev index}

On a dyadic shell starting at $k\ge1$, the squared $L^2_sH^\sigma_x$
norm contributes at most $C_\sigma k^{2\sigma-3}$ by \eqref{eq:tail}.
This is summable for $\sigma<3/2$. For the converse choose
$0<\rho<\min(1/\sqrt2,\alpha/\beta)$ and $\ell_j=\rho^j\ell_0$,
$j\ge0$, with $\ell_0$ small. Both the bands $I_{\ell_j}$ and the
shorter time intervals in \eqref{eq:band} are pairwise disjoint.
At $\sigma=3/2$ each band contributes at least a positive constant,
so counting these bands below $K_0$ and using dyadic shells for the
upper bound yields
\begin{equation}\label{eq:log}
 \int_0^T\int_{1\le|\xi|\le K_0}
 |\xi|^3|\widehat v(s,\xi)|^2\dd\xi\dd s\asymp\log K_0
 \qquad(K_0\to\infty).
\end{equation}
This completes the proof of Theorem~\ref{th:tail}. With the viscous
weight $|\xi|^2$, the same disjoint bands contribute in total an
amount comparable to $\sum_j\ell_j=\ell_0/(1-\rho)$.

\section{A fitted whole-space profile}\label{s:limit}

The return in \ret\ specifies neither a limiting center nor a shape.
We now give a sufficient condition for \ret\ which supplies both.
We separate convergence to a compact set from the identification
of a single trajectory in that set.

\subsection{The uniform fit}\label{s:profileinput}

\paragraph{Profile hypothesis \fit.}
Let $\cP\subset E\setminus\{0\}$ be nonempty and compact. On an open
neighborhood of $\cP$ suppose there are $C^1$ maps $d(g)>0$ and
$y(g)\in\R^3$ such that $(d(Y),y(Y))=(1/2,0)$ for $Y\in\cP$.
The mild solution from $g$ exists for $0\le t<d(g)$ and, for common
$C,\gamma>0$ and $0<b_*\le1/4$, satisfies
\begin{equation}\label{eq:fit}
 X_b(g)=\res_{b,y(g)}S_{d(g)-b^2/2}g,\qquad
 \dist_E(X_b(g),\cP)\le Cb^\gamma\quad(0<b\le b_*).
\end{equation}
We take the neighborhood small enough that all the displayed times
are positive. Whenever $X_b(g)$ is in the neighborhood, its fitted
time and site are $1/2$ and $0$.

\begin{lemma}\label{lem:returns}
Hypothesis \fit\ implies \ret\ on a tube
$\cA=\{g:\dist_E(g,\cP)<\delta\}$ with
$\theta(g)=d(g)-a^2/2$ and $|y(g)|<1$. For each fixed
$0<b\le b_*$,
\[
 \sup_{g\in\cA}\ \sup_{0\le t\le d(g)-b^2/2}\|S_tg\|_4<\infty .
\]
\end{lemma}
\begin{proof}
Fix the constants in \eqref{eq:fit}. Shrink the tube until
$|d(g)-1/2|<b_*^2/4$, $|y(g)|<1$ and
$2\delta<\min_{Y\in\cP}\|Y\|_4$. Compactness and continuous dependence
of the $L^4$ mild flow give a common bound through $1/2-b_*^2/4$
after a further reduction of $\delta$. This time is at least
$d(g)-b_*^2/2$. From that point through $d(g)-b^2/2$,
\eqref{eq:fit} gives the bound
$b^{-1/4}(\max_{Y\in\cP}\|Y\|_4+Cb_*^\gamma)$.

Before choosing $a$, reduce $\delta$ so that the fitted time and
site are uniformly Lipschitz on sufficiently close pairs in the tube.
Indeed compactness gives a finite cover by balls on whose enlargements
the derivatives are bounded. If the extra map $\pi$ of
Section~\ref{s:pose} is assumed, impose the same condition on it
at this stage, using its local Lipschitz bounds.
Now choose $0<a<b_*$ with $Ca^\gamma<\delta/4$.
Then $X_a(g)$ has distance at least $3\delta/4$ from the complement
of $\cA$. The bounds on $d$ give uniform positive lower and upper
bounds on the return time.
\end{proof}

\paragraph{The returning class in the whole space.}
In the notation of \cite{V}, take one class of transverse rank four
as asserted in Theorem~1.5. The excess $q$ in (1.8) of that paper
is then zero. The states of the class, including the rotations and
phases, form the compact set of poses $\cP$ of Section~7.1 there.
At settings $(1/2,0,Y)$ the ancient slice in Section~7.5 is $Y$.
Lemma~7.6 applied to this compact family gives the common neighborhood
in $E$ and common constants in (7.3). Taking scale time $-\log b$
gives \eqref{eq:fit} with $b_*\le\min(1/4,e^{-s_0})$, where $s_0$
is the common threshold in (7.3). Uniqueness of
the fitted event in Proposition~7.2 and the change of settings in
(7.5) give the restart rule. The neighborhood in $L^4$ is important
here since an ancient slice may have infinite energy. This deduction
uses the stated uniform fit of \cite{V}. The construction of the
returning class itself is outside the argument.

\subsection{The limiting site and all intermediate scales}

\begin{theorem}\label{th:profile}
Assume \fit\ and use the tube of Lemma~\ref{lem:returns} to choose
the data sets of Theorem~\ref{th:gauss}. For a solution as in
Theorem~\ref{th:tail}, take the cutoff in $B_{ji}$ with $\nu\in K_i$
and the time $T$ constructed by \eqref{eq:iteration} using the
fitted returns $\theta(g)=d(g)-a^2/2$ and $y(g)$.
There is exactly one backward singular point
$z$ in $\supp\chi$ at $T$, and
\begin{equation}\label{eq:result}
 \dist_{L^4}\big(\res_{\ell,z}v(T-\ell^2/2),\cP\big)\longrightarrow0
 \qquad(\ell\downarrow0).
\end{equation}
The distance is in the ambient vector $L^4(\R^3)$, since $v=\chi u$
need not be solenoidal. The limit is essential in time.
\end{theorem}

\begin{proof}
Use the sequence in \eqref{eq:iteration} and set
$d_n=d(g_n)$, $y_n=y(g_n)$. The sum of the displacements is at most
$\lambda/(1-a)$. For all sufficiently large $N$ this keeps
$x^{(n)}$ and its limit $z$ strictly inside the region where $\chi=1$.
By \eqref{eq:compare}, $g_{n+1}$ differs from $X_a(g_n)$
by $O(r_n^{1/4})$. The restart rule and the Lipschitz bounds in
Lemma~\ref{lem:returns} give
\[
 |d_{n+1}-1/2|+|y_{n+1}|\le C r_n^{1/4}.
\]
Summing \eqref{eq:iteration}, with
$\theta(g_n)=d_n-a^2/2$, gives
\begin{equation}\label{eq:limits}
 T-s_n=r_n^2(1/2+o(1)),\qquad z-x^{(n)}=o(r_n).
\end{equation}

At the single ratio $a$, \eqref{eq:fit} gives only the fixed
error bound $Ca^\gamma$. To make it tend to zero, we compare from an
earlier visit. Fix $0<\omega<b_*/4$. Given a small $\ell$, choose
$n$ so that $a\omega<\ell/r_n\le\omega$, and put
\[
 t=\frac{T-\ell^2/2-s_n}{r_n^2},\qquad b'=\sqrt{2(d_n-t)} .
\]
For fixed $\omega$, \eqref{eq:limits} gives $t>0$ and
$b'/(\ell/r_n)\to1$ as $\ell\downarrow0$. In particular
$a\omega/2\le b'\le2\omega$ eventually. By Lemma~\ref{lem:returns}
with $b=a\omega/2$ the reference flow has a common bound through
$t<1$ for this fixed $\omega$. Apply Lemma~\ref{lem:stability}
with $B_0=1$ directly from $s_n$ up to
$T-\ell^2/2$, even if several returns intervene. It gives
\[
 \|\res_{r_n,x^{(n)}}w(T-\ell^2/2)-S_tg_n\|_4
 \le C_\omega r_n^{1/4}.
\]
At length $r_n b'$ and site $x^{(n)}+r_n y_n$ the distance to $\cP$
is at most $C(2\omega)^\gamma+o(1)$. The ratio of this length to
$\ell$ tends to one and the displacement from $z$ divided by $\ell$
tends to zero. Translations and dilations act strongly continuously
on $L^4$, uniformly on the compact set $\cP$, and their norms in this
change tend to one. Also $\|\res_{\ell,z}h\|_4=O(\ell^{1/4})$.
The limsup in \eqref{eq:result} is thus at most $C(2\omega)^\gamma$.
Now send $\omega$ to zero.

Compactness and exclusion of zero give a ball $B_A(0)$ on which
every $Y\in\cP$ has $L^4$ norm at least $2c>0$. Hence for late
$s$ and $\ell=\sqrt{2(T-s)}$,
\[
 c\ell^{-1/4}\le\|u(s)\|_{L^4(B_{A\ell}(z))}
 \le \|v(s)\|_4\le C\ell^{-1/4}.
\]
This proves backward singularity at $z$. At a different point $z'$
where $\chi=1$ in a neighborhood, consider
$r u(T+r^2t,z'+r\,\cdot)$ on $(-1,0)\times B_2$. For each fixed
$t<0$ the corresponding balls in the coordinates of
\eqref{eq:result} escape to infinity as $r\downarrow0$.
The $L^4$ tails of a compact family are uniformly small.
Consequently the $L^3_tL^4_x$ norm on this cylinder tends to zero
by \eqref{eq:rate} and dominated convergence. For the essential
limit one can apply this argument along each sequence $r\downarrow0$,
discarding the countable union of exceptional null sets in $t$.
This contradicts \eqref{eq:spatial} at any other backward singular
point.
\end{proof}

\subsection{Tracking a single moving profile}\label{s:pose}

The full fit of \cite{V} also retains the phase and orientation.
Suppose a continuous one-parameter group $(F_s)_{s\in\R}$ acts on $\cP$ by isometries for a metric $d_\cP$ inducing
its $L^4$ topology, and the fit includes a locally Lipschitz map
$\pi$ into $(\cP,d_\cP)$ satisfying
\begin{equation}\label{eq:pose}
 \|X_b(g)-F_{-\log b}\pi(g)\|_4\le Cb^\gamma,\qquad
 \pi(X_b(g))=F_{-\log b}\pi(g)
\end{equation}
with the second identity whenever the restart is in the fitting
neighborhood. In \cite{V} the metric is
$d_\cP(Y,Z)=\sup_{s\in\R}\|F_sY-F_sZ\|_4$ by (7.2).
The tracking estimate and restart are (7.3) and (7.5).
The Lipschitz estimate in this metric is explained in the proof
of Corollary~7.9 there, using the smooth local coordinates of
Lemma~7.4 and the fit of Lemma~7.6.

\begin{corollary}\label{cor:pose}
In Theorem~\ref{th:profile}, assume also the fit just described.
There is a unique $Y_*\in\cP$ such that
\[
 \mathop{\rm ess\,lim}_{\ell\downarrow0}
 \|\res_{\ell,z}v(T-\ell^2/2)-F_{-\log\ell}Y_*\|_4=0.
\]
\end{corollary}
\begin{proof}
Express every fitted profile in the same scale coordinates by
putting $Y_n=F_{\log r_n}\pi(g_n)$. The isometry and restart
properties give
\[
 d_\cP(Y_{n+1},Y_n)
 =d_\cP\big(\pi(g_{n+1}),\pi(X_a(g_n))\big)\le Cr_n^{1/4}.
\]
The errors are summable, so $Y_n\to Y_*$
in the compact metric space. In the intermediate-scale comparison
above, the approximating state is now
$F_{-\log b'}\pi(g_n)=F_{-\log(r_n b')}Y_n$.
Since $r_n b'/\ell\to1$, its distance from $F_{-\log\ell}Y_*$
tends to zero by isometry and continuity. Letting $\omega$ decrease
to zero proves the limit. Two candidate trajectories approaching
each other in $L^4$ also approach each other in $d_\cP$ by compactness.
Their distance in that metric is constant, proving uniqueness.
\end{proof}

\section{Finite-time loss and the zeroth law}\label{s:logical}

Return to physical time. For a window of length $\ell^2/\nu$ ending
at $T/\nu$, \eqref{eq:band} gives
\[
 \int_{(T-\ell^2)/\nu}^{T/\nu}
 \nu\|\nabla P_{I_\ell}(\chi U)(t)\|_2^2\dd t\asymp\nu^2\ell .
\]
The same order holds on $[0,T/\nu]$. Thus the singularity requires
energy at arbitrarily high frequencies, yet the total viscous loss
over the disjoint bands is finite. The logarithm in \eqref{eq:log}
appears only upon inserting one more power of $|\xi|$.

For an observation time $H$ the quantities in the long-time
question are formed from
\[
 U_{\rm rms,\nu}(H)^2=\frac1{H|\Om|}\int_0^H\|U(t)\|_2^2\dd t,
 \qquad
 \varepsilon_\nu(H)=\frac{\nu}{H|\Om|}
                  \int_0^H\|\nabla U(t)\|_2^2\dd t .
\]
A formulation for weak continuations must specify the treatment of
any additional energy defect and the meaning of the averages if
limits fail to exist. At fixed $\nu$ the contribution of the entire
interval $[0,T/\nu]$ to $\varepsilon_\nu(H)$ tends to zero as
$H\to\infty$. The proposed lower bound $c\,U_{\rm rms,\nu}^3/L$ would require a
comparison of long-time averages uniform in $\nu$. The estimates
above give no such comparison. Under \ret, a single sequence of
returns accumulating in finite time suffices to contradict
almost-sure regularity.

\end{document}